\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The free word problem for modular ortholattices in three variables},
            pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\MOL}{\mathsf{MOL}}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\HT}{\mathrm{H}_{10}(\Q)}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\mathsf{T}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\leaves}[1]{\ell(#1)}
\title{The free word problem for modular ortholattices\\in three variables}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The free word problem for modular ortholattices is equivalent under
computable many-one reductions to Hilbert's tenth problem over \(\Q\).
We construct a three-variable identity valid exactly when a given
system of homogeneous quadratic equations over \(\Z\) has a nonzero
rational solution. Conversely, we reduce validity of any equation to
the existence of a rational zero of an integral polynomial of degree
at most four. Using Bhargava and Burungale's Diophantine definition
of \(\Z\) in \(\Q\), we obtain
\(\Sigma^0_1\)-completeness on three or more generators. The free
algebra on two generators has 96 elements.

Suppose the involution of a free skew field fixes the ground field
pointwise and permutes the free generators. For every Hermitian linear
pencil, some totally isotropic subspace of maximum dimension has a
basis of constant columns. Both reductions use the case of lines.
Every failed identity has a counterexample of height at most the total
number of leaves in its two term trees. In particular, every modular
ortholattice is proatomic.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

In a finitely presented algebra one can use each of the defining
relations to compare two words. How much of the difficulty of the word
problem survives when one removes all the relations? For modular
ortholattices, Roddy constructed a three-generated finitely presented
algebra with unsolvable word problem \cite{Roddy}. Herrmann, Micol and
Roddy subsequently proved undecidability for the free algebra on three
generators in the variety of \(n\)-distributive modular ortholattices,
for each fixed \(n\geq14\) \cite[Theorem~1]{HMR}. Their argument uses
the distributive law of order \(n\) to control the geometry in which a
presentation is realized. An identity valid under this additional law
may fail when the law is removed.

Harding and Wang ask whether the free word problem is decidable for all
modular ortholattices \cite[Problem~5]{HW}. Higuchi \cite{Higuchi}
proves undecidability for the larger variety of orthomodular lattices.
A counterexample there need not satisfy the modular law. We will
obtain modular counterexamples by starting with a question about
rational points. To each system of quadrics we associate one identity.
A rational projective point gives a proof of the identity, and the
absence of such a point gives a space in which the identity fails.

A modular ortholattice (MOL) is a bounded modular lattice with an
order-reversing involution \(x\mapsto x^\perp\) satisfying
\(x\wedge x^\perp=0\) and \(x\vee x^\perp=1\).
Write \(\MOL\) for the variety of these algebras.
Let \(\Eq_k(\MOL)\) be the identities in at most \(k\) variables valid
in this variety, and let \(\Eq(\MOL)\) allow any finite number of
variables. Equality of two terms on the free generators of
\(F_{\MOL}(k)\) is precisely membership of their equation in
\(\Eq_k(\MOL)\). Write \(\HT\) for the set of integral polynomials,
in any finite number of variables, that have a rational zero.

\begin{theorem}\label{thm:equiv}
For every \(k\geq3\) there are computable many-one equivalences
\[
  \HT \equiv_{\mathrm m} \Eq_k(\MOL) \equiv_{\mathrm m} \Eq(\MOL).
\]
The reduction from \(\HT\) uses only equations of the form
\(T(X,Y,Z)=0\). The reduction to \(\HT\) gives polynomials of degree
at most four.
\end{theorem}

A many-one reduction sends each instance to a single instance with the
same answer. Both constructions are independent of the arithmetic
input used in the next corollary.

\begin{corollary}\label{cor:main}
Using Bhargava and Burungale's Diophantine definition of the integers in
the rationals \cite[Theorem~A and Corollary~1.2(1)]{BB},
\(\Eq_k(\MOL)\) is \(\Sigma^0_1\)-complete for every \(k\geq3\), as is
\(\Eq(\MOL)\). The threshold is sharp.
\end{corollary}

\begin{proof}
Fix a computably enumerable set \(E\subseteq\mathbb N\) complete under
many-one reductions. By the cited result, \(E\), viewed as a subset
of \(\Q\), has a Diophantine definition over \(\Q\). After clearing
denominators, write its defining equations as
\(f_i(N,\mathbf W)=0\), with \(f_i\in\Z[N,\mathbf W]\).
Then \(P=\sum_i f_i^2\) is a fixed polynomial satisfying
\[
   n\in E \quad\Longleftrightarrow\quad
   P(n,\mathbf w)=0\ \text{for some }\mathbf w\in\Q^b .
\]
Specializing \(N\) reduces \(E\) to \(\HT\), and enumeration of
rational tuples shows that \(\HT\) is computably enumerable.
Theorem~\ref{thm:equiv} gives the completeness assertions.

For two generators the free orthomodular lattice
\(MO_2\times\mathbf{2}^{\,4}\) is already modular
\cite[arXiv version, p.~8, Theorem~4.5 and subsequent discussion]{HW}.
The factor \(MO_2\) has four atoms and height two. Thus the free
modular ortholattice on two generators has \(6\cdot16=96\) elements.
\end{proof}

We give the reduction to three variables first in its homogeneous form.
The height of a lattice is the supremum of the lengths of its finite
chains, each length counting strict inclusions.

\begin{theorem}\label{thm:red}
Given symmetric integral \(m\times m\) matrices \(B_1,\ldots,B_r\),
with \(m,r\geq1\), one can compute a term \(T_B(X,Y,Z)\) such that
\begin{equation}\label{eq:red}
  \MOL\models T_B=0
  \quad\Longleftrightarrow\quad
  \exists\,a\in\Q^m\setminus\{0\}\quad
  a^\tr B_s a=0\quad(1\leq s\leq r).
\end{equation}
If the identity fails, it fails in a subspace ortholattice of height
\(2\max\{m,r+1\}\) over the free skew field on \(r\) letters over
\(\Q\). For explicitly listed matrices with entries written in binary,
the term can be constructed in polynomial time, even as a tree.
\end{theorem}

To see why quadrics enter, suppose we could require independent vectors
\(p_1,\ldots,p_m\) in an anisotropic Hermitian space to have Gram matrix
\[
  \big(\pair{p_i}{p_j}\big)_{i,j=1}^m=\sum_{s=1}^r B_s\,\xi_s .
\]
A rational projective point, written as a primitive integral column \(a\),
would give a vector \(\sum_i p_i a_i\) of zero norm. Primitivity ensures
that this vector is nonzero even in positive characteristic. Conversely,
if there is no such point, we can try to take the \(\xi_s\) to be free
letters. On rational columns the resulting form is anisotropic by
construction. What if the coordinates of a column are rational functions
of the very letters occurring in its Gram matrix?

Section~\ref{sec:pencil} answers this question. The same answer permits
us to replace an arbitrary failed identity by a finite-dimensional
calculation. Write \(\leaves{s}\) for the number of variable and constant
occurrences in the tree of \(s\), counting repetitions.

\begin{theorem}\label{prop:proatomic}
If \(s=t\) fails in a modular ortholattice, it fails in one of height at
most \(\leaves{s}+\leaves{t}\). More precisely, one can take either a
lattice of height at most three or the full subspace lattice of a
finite-dimensional anisotropic Hermitian space over a free skew
field with ground field \(\Q\) or \(\F_p\).
\end{theorem}

The proof in Section~\ref{sec:append} records just the additions and
orthogonalities needed to witness a failure. Section~\ref{sec:upper}
uses this record to recover polynomial equations from an identity.
Sections~\ref{sec:frame} and~\ref{sec:three} go in the opposite direction.
There the difficulty is to enforce the displayed Gram matrix by lattice
operations alone, with no relations imposed on the three generators.

\section{Hermitian pencils over a free skew field}\label{sec:pencil}

Let \(k\) be a commutative field, \(\cA=k\langle x_1,\ldots,x_h\rangle\)
the free associative algebra, and \(D\) its universal skew field of
fractions. Throughout this section the involution fixes \(k\) pointwise
and permutes the letters in cycles of length one or two. It extends
uniquely from \(\cA\) to \(D\). Indeed, a square matrix of
size \(n\) is full if it has no factorization through a smaller size.
Conjugate transpose preserves fullness by reversing factorizations.
The universal localization at the full matrices \cite[Theorem~1]{Cohn}
therefore extends the map to the opposite skew field, and uniqueness
makes its square the identity. We use right vector spaces. A star on a
matrix denotes conjugate transpose.

A pencil is a matrix with entries in the \(k\)-span of \(1,x_1,\ldots,x_h\).
For a Hermitian pencil \(H=H^*\) of size \(l\), a subspace \(U\) of
\(D^l\) is totally isotropic if \(u^*Hv=0\) for all \(u,v\in U\).
In particular, \(H\) is anisotropic if \(v^*Hv=0\) implies \(v=0\).
For a constant subspace \(S\leq k^l\), write \(S_D\) for its right
\(D\)-span. It has dimension \(\dim_k S\), as one sees by extending
a basis of \(S\) to a basis of \(k^l\).

\begin{theorem}\label{lem:pencil}
Suppose \(*\) fixes \(k\) pointwise and permutes the free generators
of \(D\). Let \(H=H^*\) be a pencil of size \(l\). If \(D^l\) contains
a totally isotropic subspace of dimension \(q\) for \(H\), there is a
\(q\)-dimensional subspace \(S\leq k^l\) such that
\(a^\tr H b=0\) in \(\cA\) for all \(a,b\in S\). Conversely, any such
\(S\) gives the totally isotropic subspace \(S_D\). In particular,
\begin{equation}\label{eq:anis}
  H\text{ is anisotropic over }D
  \quad\Longleftrightarrow\quad
  c^\tr Hc\ne0\text{ in }\cA\text{ for every }0\ne c\in k^l .
\end{equation}
\end{theorem}

For a single letter \(t=t^*\) and \(\operatorname{char}k\ne2\), this
is Amer's theorem on the common linear spaces of two quadrics
\cite[arXiv version, appendix by J.-L. Colliot-Thélène, Theorem~A.4]{HT}.
Indeed, \(D=k(t)\), and polarization identifies the condition on \(S\)
with the vanishing of both quadratic forms on \(S\). In characteristic
two the distinction matters. An alternating bilinear form vanishes on
every pair \((a,a)\) and can still be nonzero on \((a,b)\).

The dimension descends to \(k\). The given subspace may have no constant
basis, as the line through \((1,x_1)^\tr\) for the zero pencil shows.
We encode the rational functions in a basis by linear equations and
apply a rank theorem to a larger pencil.

\subsection{Linear equations for rational columns}

We use two facts recalled or proved in \cite[p.~4, Theorem~1 and the
preceding discussion]{FR}. Every element of \(D\) occurs as an entry
of the inverse of a square pencil. Also, if a square pencil \(L\) of
size \(N\) has rank \(N-q\) over \(D\), with \(q>0\), there are
\(U,V\leq k^N\) such that
\begin{equation}\label{eq:hole}
  u^\tr L v=0\quad(u\in U,\ v\in V),
  \qquad \dim U+\dim V=N+q .
\end{equation}
Indeed, by the theorem of Fortin and Reutenauer there are invertible
constant matrices \(F,G\) such that \(FLG\) has a zero block of size
\((N-i)\times(N-j)\) with \(i+j=N-q\). Take \(U\) to be spanned by the
transposes of the corresponding rows of \(F\), and \(V\) by the
corresponding columns of \(G\). This applies also over a finite field.
Dimensions of constant spaces will be taken over \(k\).

\begin{lemma}\label{lem:real}
Let \(P\in D^{l\times q}\) have rank \(q>0\). For some \(d\geq q\)
there are a constant matrix \(C\in k^{l\times d}\), a matrix
\(Z\in D^{d\times q}\) whose rows are linearly independent over \(k\),
and a pencil \(A\) of size \((d-q)\times d\) such that
\begin{equation}\label{eq:real}
  P=CZ,\qquad \ker_D A=\im_D Z,\qquad \rk_D A=d-q .
\end{equation}
\end{lemma}

\begin{proof}
Write \(P_{ij}=a_{ij}^\tr M_{ij}^{-1}b_{ij}\), where \(M_{ij}\) is a
square pencil and \(a_{ij},b_{ij}\) are coordinate columns. Put
\(M=\diag_{i,j} M_{ij}\). Give \(B\) block rows \(b_{ij}e_j^\tr\)
and \(C_0\) block columns \(e_i a_{ij}^\tr\), where the \(e_j\) and
\(e_i\) are coordinate columns in \(k^q\) and \(k^l\), respectively.
Then \(P=C_0M^{-1}B\). Set
\[
   Z_0=\begin{pmatrix}M^{-1}B\\ I_q\end{pmatrix},
   \qquad A_0=\begin{pmatrix}M&-B\end{pmatrix}.
\]
Then \(\ker_D A_0=\im_D Z_0\). Take a maximal subset of the rows
of \(Z_0\) independent over \(k\), and let \(Z\) consist of these
\(d\) rows. Thus \(Z_0=RZ\) for a constant matrix \(R\) containing an
identity submatrix. It follows that \(R\) is injective over \(D\),
that \(Z\) has rank \(q\) by the last \(q\) rows of \(Z_0\), and
that \(P=CZ\) with \(C=(C_0\ \ 0)R\). For any \(u\in D^d\),
\[
   A_0Ru=0 \quad\Longleftrightarrow\quad
   Ru=RZb\ \text{for some }b\in D^q
   \quad\Longleftrightarrow\quad u\in\im_D Z .
\]
The matrix \(A_0R\) has rank \(d-q\). Choose a subset of its rows
forming a basis of its left row space over \(D\). The resulting pencil
\(A\) has the same right kernel.
\end{proof}

\subsection{A zero block and a totally isotropic subspace}

\begin{proof}[Proof of Theorem~\ref{lem:pencil}]
Extension of scalars gives the converse, and \(q=0\) is immediate.
Suppose \(q>0\) and let the columns of \(P\) be a basis of the given
space. Apply Lemma~\ref{lem:real}. The equation \(P^*HP=0\) becomes
\(Z^*C^\tr HCZ=0\). If \(d=q\), then \(Z\) is invertible and the columns
of \(C\) suffice. For \(d>q\) form the Hermitian pencil
\[
  L=\begin{pmatrix} C^\tr HC & A^*\\ A&0\end{pmatrix},
  \qquad N=2d-q .
\]
The projection of \(\ker_D L\) onto the first \(d\) coordinates is an
isomorphism onto \(\im_D Z\). In fact the lower equation forces the
first component to be \(Zb\). For the second component \(w\) we must
solve
\[
        A^*w=-C^\tr HCZb .
\]
Since \(AZ=0\), we have \(\im_D A^*\subseteq\ker_D Z^*\).
Taking adjoints preserves rank over \(D\), so both spaces have
dimension \(d-q\). The right side belongs to this common space by
\(Z^*C^\tr HCZ=0\). Since \(A^*\) is injective there is a unique
solution, proving the assertion. In particular, \(L\) has nullity \(q\).

Choose \(U,V\) by \eqref{eq:hole} and put \(S=U\cap V\), \(T=U+V\).
Hermitian symmetry gives \(t^\tr Ls=0\) for \(t\in T\), \(s\in S\).
Thus \(L(S_D)\) lies in the right annihilator
\(\{z\in D^N:t^\tr z=0\text{ for all }t\in T\}\), of dimension
\(N-\dim T\). As \(\dim S+\dim T=N+q=2d\), we find
\[
 \dim_D(S_D\cap\ker_D L)
   =\dim S-\dim_D L(S_D)
   \geq\dim S+\dim T-N=q .
\]
Hence \(S_D\) contains the entire kernel of \(L\). Its projection
onto the first \(d\) coordinates contains every column of \(Z\).
If the corresponding projection of \(S\) were a proper subspace of
\(k^d\), a nonzero constant row would annihilate \(Z\), contrary to
the independence of its rows. Thus \(\dim S\geq d\). Since
\(S\subseteq T\) and their dimensions sum to \(2d\), we have
\(S=T\) and \(\dim S=d\).

We still have to remove the last \(d-q\) coordinates. Let \(W\) be the
projection of \(S\) to these coordinates and set
\[
   K=\{a\in k^d:(a,0)\in S\},\qquad K_0=K\cap\ker_k C .
\]
Since \(S\subseteq T\), the form of \(L\) vanishes on \(S\times S\).
Taking both arguments in \(K\times\{0\}\) eliminates the two
off-diagonal blocks and gives
\begin{equation}\label{eq:section}
   (Ca)^\tr H(Cb)=0\qquad(a,b\in K).
\end{equation}
How much dimension can we lose on applying \(C\)? For \(a\in K_0\)
we have \(L\binom{a}{0}=\binom{0}{Aa}\). Pairing with every element
of \(S\) gives \(w^\tr Aa=0\) for all \(w\in W\). By right linearity,
\(A((K_0)_D)\) lies in the right annihilator of \(W\) in \(D^{d-q}\).
Moreover, \(A\) is injective on \((K_0)_D\), since a vector in its
kernel there has the form \(Zb\) with \(0=CZb=Pb\), forcing \(b=0\).
It follows that
\[
 \dim K_0\leq d-q-\dim W,\qquad
 \dim K=d-\dim W .
\]
Thus \(\dim C(K)=\dim K-\dim K_0\geq q\).
By \eqref{eq:section}, the pencil vanishes on every pair of columns
in any \(q\)-dimensional subspace of \(C(K)\).
\end{proof}

Even for one letter, the choice of involution matters. On \(\Q(x)\)
take \(x^*=2/x\). For \(H=\diag(1,-2)\) the norm of \((x,1)^\tr\)
is \(x^*x-2=0\), whereas \(a^2-2b^2\ne0\) for every nonzero
rational column \((a,b)^\tr\).

The degree restriction enters when we apply \eqref{eq:hole} to \(L\).
Even over the field \(k(x)\) with \(x^*=x\), the polynomial matrix
\[
    \begin{pmatrix}1&x\\x&x^2\end{pmatrix}
\]
kills \((-x,1)^\tr\), although its quadratic form on a constant column
\((a,b)^\tr\) is \((a+bx)^2\), nonzero unless \(a=b=0\).

With two letters, freeness matters even in degree one. Over \(\Q\)
consider the three forms
\[
   f_0=2uv-w^2,\qquad f_1=vw-2u^2,\qquad f_2=uw-v^2 .
\]
At a common zero, \(u=0\) forces \(v=w=0\), while \(u\ne0\) gives
\((v/u)^3=2\). Thus there is no rational projective point. Yet over
the commutative field \(\Q(x,y)\) the form \(f_0+xf_1+yf_2\)
vanishes at \((1,x,y)\). Let \(H_i\) be the symmetric matrix of \(f_i\).
For free self-adjoint letters \(x,y\) and \(z=(1,x,y)^\tr\), the same
calculation gives
\[
  z^*(H_0+H_1x+H_2y)z
     =\tfrac12(x^2y+yx^2-2xyx)\ne0 .
\]
Theorem~\ref{lem:pencil} rules out every nonzero isotropic column
over the free skew field.

\section{Finite-height witnesses}\label{sec:append}

In a finite-dimensional anisotropic Hermitian space, subspaces \(S,T\)
satisfy \(S\leq T\) exactly when \(S\) is
orthogonal to \(T^\perp\). To witness failure it suffices to find
one vector in \(S\) and one in \(T^\perp\) whose pairing is nonzero.
We will follow just these two vectors through the two term trees.
First we explain in what sense we can speak of vectors when the
original lattice has no given representation.

\subsection{Two labelled trees}

By Herrmann and Roddy \cite[Corollary~4.6]{HR}, every variety of
modular ortholattices is generated by its simple members. We can
therefore start with a simple counterexample. Set aside for now the
case of height at most three. If the lattice contains a chain of
five elements, Micol's coordinatization theorem
\cite[Corollary~4.16]{Micol} identifies it, as an ortholattice, with
the lattice \(\LL(R)\) of principal right ideals of a simple unital
\(*\)-regular ring \(R\). This includes infinite height
\cite[proof of Corollary~6.5]{HN}.

The ring is von Neumann regular, meaning that for every \(x\) there
is a \(y\) with \(xyx=x\). Its involution is proper in the sense of
the implication below. Joins and meets
of principal right ideals are sums and intersections, and
\begin{equation}\label{eq:proper}
 I^\perp=\{y\in R:x^*y=0\text{ for all }x\in I\},
 \qquad x^*x=0\ \Longrightarrow\ x=0 .
\end{equation}
Since \(R\) is simple, each nonzero central element generates \(R\)
as an ideal and thus has a central inverse. The center is a field.
Its prime field \(k\) is fixed pointwise by the involution. We will
only need \(R\) as a vector space over \(k\), together with the
\(R\)-valued bilinear pairing \((x,y)\mapsto x^*y\).

Fix an inclusion \(s\leq t\). Push complements down to the leaves in
\(s\) and \(t^\perp\) by De Morgan's laws, simplifying complements of
constants and double complements. Denote the two resulting trees by
\(s_+\) and \(t_-\), and let \(j(u)\) count the join nodes of a tree \(u\).
Over \(k\) introduce a vector space \(F\) with a distinguished basis
of size
\begin{equation}\label{eq:count}
   d=2+j(s_+)+j(t_-)\leq\leaves{s}+\leaves{t}.
\end{equation}
Use two basis vectors \(\rho,\sigma\) to label the roots. At a meet,
give both children the label of their parent. At a join with label
\(a\), give the children the labels \(e\) and \(a-e\), using a fresh
basis vector \(e\). Each join requires one new basis vector. The bound in \eqref{eq:count}
follows since a binary tree with \(l\) leaves has \(l-1\) binary nodes. Each label
has integral coordinates before we pass to \(k\).

Suppose \(s\not\leq t\) at an evaluation in \(\LL(R)\). By
\eqref{eq:proper} and double orthocomplementation we can choose
\(x\in s_+\) and \(y\in t_-\) with \(x^*y\ne0\), where a term here
denotes its value. Send \(\rho,\sigma\) to \(x,y\). At a join, write
the chosen element as a sum of elements of the two child ideals and
send \(e\) to the first summand. At a meet the same element belongs
to both ideals. This defines a \(k\)-linear map \(\phi:F\to R\)
taking each label into its corresponding ideal. Different occurrences
of a variable can receive different elements.

There are two constraints at the leaves. Labels at \(0\) must map to
zero. If \(a,b\) label occurrences of \(X,X^\perp\), respectively,
anywhere in the two trees, then \(\phi(a)^*\phi(b)=0\). We next
determine all the vanishing needed to test the two roots.

\subsection{The pairings forced by the leaves}

Let \(K_0\leq F\) be spanned by the labels at \(0\), and let
\(W\leq F\otimes_k F\) be spanned by
\[
   a\otimes b,\quad b\otimes a
   \qquad (a,b\text{ labels at }X,X^\perp
                   \text{ for the same variable }X).
\]
For a subspace \(K\leq F\) put
\[
  N(K)=W+K\otimes F+F\otimes K .
\]
If \(K\subseteq\ker\phi\), then the \(k\)-linear map
\[
   B_\phi:F\otimes_k F\longrightarrow R,\qquad
   a\otimes b\longmapsto\phi(a)^*\phi(b)
\]
annihilates \(N(K)\). In particular, \(z\otimes z\in N(K)\) forces
\(\phi(z)=0\) by properness. This suggests the closure rule
\begin{equation}\label{eq:closure}
   z\otimes z\in N(K)\quad\Longrightarrow\quad z\in K .
\end{equation}
Let \(K_*\) be the least subspace containing \(K_0\) and satisfying
\eqref{eq:closure}. Starting at \(K_0\), adjoin one vector violating
the rule at a time, taking the span after each step. Each strict
step raises dimension. By monotonicity of \(N\), every step stays
inside every closed subspace containing \(K_0\). Thus the process
ends at \(K_*\) independently of the choices. This existence argument
requires no algorithm for finding a violating vector.

In particular \(\ker\phi\) is closed and contains \(K_0\), so
\(K_*\subseteq\ker\phi\). As \(B_\phi\) kills \(N(K_*)\) and
\(B_\phi(\rho\otimes\sigma)=x^*y\ne0\), a failure in \(\LL(R)\)
implies
\begin{equation}\label{eq:survive}
                \rho\otimes\sigma\notin N(K_*) .
\end{equation}
For example, consider the modular inclusion
\[
          X\wedge\big(X^\perp\vee(X\wedge Y)\big)\leq Y .
\]
On the left the join splits \(\rho\) into \(e\) at \(X^\perp\) and
\(\rho-e\) at \(X\wedge Y\). The two occurrences of \(X\) give
\(\rho\otimes e,(\rho-e)\otimes e\in W\). Subtracting gives
\(e\otimes e\in W\), so \(e\in K_*\). The \(Y\)-leaves give
\((\rho-e)\otimes\sigma\in W\), and hence
\(\rho\otimes\sigma\in N(K_*)\). The inner meet with \(X\) supplied
the second tensor in the subtraction. Without it the inclusion can
fail, as it does for two distinct nonorthogonal lines in a Euclidean
plane.

For the converse we will build a form that retains every pairing
surviving in the tensor quotient. The freedom to choose a division
ring is useful here.

\begin{proposition}\label{prop:pair}
For any prime field \(k\), condition \eqref{eq:survive} holds if and only
if \(s\leq t\) fails in the subspace lattice of some finite-dimensional
anisotropic Hermitian space over a division ring with prime field \(k\).
In that case we may take a free skew field over \(k\) and dimension
\(\dim_k(F/K_*)\).
\end{proposition}

\begin{proof}
A failure in a Hermitian space yields the same labelling as above,
with vectors in place of ring elements and their Hermitian pairing in
place of \(x^*y\). This gives \eqref{eq:survive}.

Conversely let \(V=F/K_*\), let \(\bar a\) denote the class of \(a\),
and consider the bilinear map
\[
 \beta:V\times V\longrightarrow E=(F\otimes F)/N(K_*),
 \qquad \beta(\bar a,\bar b)=[a\otimes b].
\]
This is well defined since \(N(K_*)\) contains both \(K_*\otimes F\)
and \(F\otimes K_*\). The space \(N(K_*)\) is invariant under interchange
of the tensor factors, so \(\beta(v,w)=0\) implies \(\beta(w,v)=0\).
By \eqref{eq:survive} we have \(E\ne0\), and by \eqref{eq:closure},
\(\beta(v,v)\ne0\) for \(v\ne0\). Choose bases of \(V,E\) and write
\(\beta_p(v,w)=v^\tr M_p w\) for the coordinates of \(\beta\).
Take distinct free letters \(X_p,Y_p\) with \(X_p^*=Y_p\), and form
the Hermitian pencil
\begin{equation}\label{eq:universal}
      H=\sum_p (M_p X_p+M_p^\tr Y_p).
\end{equation}
For constant columns we have
\[
   v^\tr H w=\sum_p\big(\beta_p(v,w) X_p+\beta_p(w,v)Y_p\big).
\]
Thus \(v^\tr H w=0\) exactly when \(\beta(v,w)=0\). Even in
characteristic two, the two letters in each pair are independent.
In particular the norm of every nonzero constant column is nonzero.
By Theorem~\ref{lem:pencil}, \(H\) is anisotropic over the free skew
field \(D\) on these letters.

On \(D^{\dim V}\) use the form \(\pair{v}{w}=v^*Hw\). Its restriction
to every subspace is nondegenerate by anisotropy. In finite dimension
one can therefore project onto any subspace along its orthogonal
complement by solving the Gram equations in a basis of the subspace.
The full subspace lattice with this orthocomplementation is an MOL.

Assign to each variable the right span of the columns \(\bar a\) at
its positive occurrences, taking the empty span to be zero. If \(b\)
labels a negative occurrence of the same variable, both orders of the
tensor pair belong to \(W\). Hence \(\bar b\) is orthogonal to the
assigned subspace by \eqref{eq:universal} and sesquilinearity.
Labels at \(0\) vanish, and those at \(1\) are unrestricted.
At a meet the same column belongs to both child spaces. At a join
the parent column is the sum of the two child columns. Induction
puts \(\bar\rho\) in the value of \(s\) and \(\bar\sigma\) in the
value of \(t^\perp\). By \eqref{eq:survive} their pairing has a
nonzero \(X_p\)-coefficient for some \(p\). Thus \(s\not\leq t\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:proatomic}]
Choose a simple counterexample and interchange \(s,t\) if necessary
so that \(s\not\leq t\). At height at least four,
\eqref{eq:survive} holds over the prime field of the coordinatizing
ring. Proposition~\ref{prop:pair} gives a subspace lattice of height
\[
     \dim_k(F/K_*)\leq 2+j(s_+)+j(t_-)
                        \leq\leaves{s}+\leaves{t}.
\]
At height at most three we can keep the counterexample unless the
leaf count is two. Then both sides reduce to literals or constants.
Any two distinct such expressions can be separated by assigning
zeros and ones to the variables in the two-element Boolean algebra.
\end{proof}

In the terminology of Herrmann and Roddy, an MOL is \emph{proatomic}
if it belongs to the variety generated by the finite-height MOLs.
Theorem~\ref{prop:proatomic} implies that every MOL is proatomic.
By \cite[Theorem~1.1]{HR} every MOL consequently admits an atomic
extension, that is, an embedding in an MOL in which every nonzero
element lies above an atom. This answers \cite[Problem~5.2]{HR}.

The restriction to identities matters. For implications with
equational hypotheses the corresponding conclusion fails. As recalled
in \cite[\S4.5]{HR}, some MOLs lie outside the quasivariety generated
by those of finite height. Nor does our construction require the new
counterexample to lie in the variety generated by the original one.

The equality of varieties just proved is
\(\MOL=\MOL_{\mathrm{art}}\) in the notation of Herrmann and Niemann.
Their characterization \cite[Corollary~6.5]{HN} therefore implies
that every subdirectly irreducible unital \(*\)-regular ring is
representable. Here a representation is a \(*\)-embedding into the
ring of adjointable endomorphisms of a vector space over a division
ring with involution, equipped with an anisotropic sesquilinear form
for which orthogonality is symmetric.

\section{From an identity to a rational point}\label{sec:upper}

A bound on height does not give a finite list of operation tables.
Even the subspace lattice of \(\Q^2\) contains infinitely many
lines. What we can bound is the length of a derivation using
\eqref{eq:closure}. Its coefficients will be the unknowns of our
polynomial system.

\subsection{One system for all prime fields}

\begin{lemma}\label{lem:cert}
From \(s\leq t\) one can compute a finite system of polynomial equations
over \(\Z\) of degree at most two whose solvability over a prime field
\(k\) is equivalent to \(\rho\otimes\sigma\in N(K_*)\) over \(k\).
\end{lemma}

\begin{proof}
Take \(d\) unknown columns \(z_1,\ldots,z_d\) of length \(d\), with
\(d\) as in \eqref{eq:count}. Write \(K_i=K_0+\spn_k\{z_1,\ldots,z_i\}\).
Impose
\begin{equation}\label{eq:cert}
 z_i\otimes z_i\in N(K_{i-1})\quad(1\leq i\leq d),
 \qquad \rho\otimes\sigma\in N(K_d).
\end{equation}
We allow zero columns and dependent columns. Thus any construction
of \(K_*\) can be padded with zeros to give \(d\) steps. Conversely,
induction using \eqref{eq:closure} gives \(K_i\subseteq K_*\) for
every sequence satisfying the first \(d\) conditions.

For \(0\leq i\leq d\), form a list \(G_i\) starting with the given
generators of \(W\). For each label \(b\) at \(0\) and each \(b=z_j\)
with \(j\leq i\), append \(b\otimes e\) and \(e\otimes b\) for every
basis vector \(e\) of \(F\). Thus \(G_i\) spans \(N(K_i)\) over any
prime field, with no need to choose a basis depending on the field.
Write \eqref{eq:cert} as
\[
 z_i\otimes z_i=\sum_{g\in G_{i-1}}\lambda_{ig}g
       \quad(1\leq i\leq d),\qquad
 \rho\otimes\sigma=\sum_{g\in G_d}\mu_g g ,
\]
using a fresh scalar for each list entry in each test. Comparing
coordinates gives integral equations. The only products of unknowns
are entries of \(z_i\otimes z_i\) and coefficients times entries
of individual columns.
\end{proof}

Use both \(s\leq t\) and \(t\leq s\), with disjoint unknowns, and call
the combined system \(\Phi_{s,t}\). By Proposition~\ref{prop:pair},
solvability over \(k\) means that the identity holds in every
finite-dimensional anisotropic Hermitian space with that prime field,
where identities are evaluated in the full subspace lattice.
We have proved that
\begin{equation}\label{eq:split}
 \MOL\models s=t
 \quad\Longleftrightarrow\quad
 \begin{cases}
 s=t\text{ holds in all MOLs of height at most three},\\
 \Phi_{s,t}\text{ has a solution over every }\F_p,\\
 \Phi_{s,t}\text{ has a solution over }\Q .
 \end{cases}
\end{equation}
Each test lattice is an MOL, giving necessity.
Theorem~\ref{prop:proatomic} gives sufficiency.

Existentially closing \(\Phi_{s,t}\) gives one ring sentence.
Ax's theorem \cite[Theorem~\(13''\), p.~265]{Ax} decides whether
it holds in every finite prime field. The witnesses may depend on
\(p\). We keep the equations simultaneous, since a sum of squares
can vanish over a finite field with some summands nonzero.

\subsection{The lattices of height at most three}

\begin{lemma}\label{lem:low}
Validity of an identity in all modular ortholattices of height at
most three is decidable.
\end{lemma}

\begin{proof}
At height at most two the values of the variables, their complements,
and the two bounds already form a subalgebra. For \(k\) variables it
suffices to check finite tables of size at most \(2k+2\).

At height three, all maximal chains have the same length by
modularity. Each element other than \(0,1\) is therefore either an
atom \(p\) or the complement \(p^\perp\) of an atom, and the two
levels are disjoint.
Make a simple graph on the atoms by joining \(p\) to \(q\) when
\(p\leq q^\perp\). Two distinct atoms have a join of rank two, so they
have exactly one common neighbor, namely \((p\vee q)^\perp\).
There are at least three atoms. In a maximal chain \(0<p<l<1\),
the atoms \(p,l^\perp\) are distinct and their common neighbor
is a third atom.

Conversely, given a simple graph on at least three vertices in which
each pair of distinct vertices has exactly one common neighbor, take
two disjoint copies of its vertices as points \(p\) and lines \(p^\perp\).
Put \(p<q^\perp\) precisely along edges, and adjoin \(0,1\).
Two distinct points join to the line indexed by their common neighbor,
and dually for the meet of two lines. A nonincident point and line
meet at \(0\) and join to \(1\). Interchanging the copies and the
bounds gives an orthocomplementation. Every vertex lies on a triangle, so each
point lies on a line and conversely. The ranks \(0,1,2,3\) satisfy
\[
   \rk(a)+\rk(b)=\rk(a\wedge b)+\rk(a\vee b)
\]
by these rules. For \(a\leq c\) this gives equal ranks on the two
sides of \(a\vee(b\wedge c)\leq(a\vee b)\wedge c\), proving modularity.

To detect a failure, enumerate simple graphs on at most as many
vertices as there are subterm occurrences. Retain only graphs in which
each pair of distinct vertices has at most one common neighbor. Label each occurrence by a bound, a point or a line, consistently
for repeated variables. Check the operations and require distinct
values at the roots. For each join of distinct points or meet of
distinct lines the required common neighbor must be present.
Any failure gives such a record on the induced graph of the vertices
used.

\newpage
To realize a record, first add three isolated vertices. At each round
give each unordered pair of distinct vertices lacking a common
neighbor its own new vertex adjacent only to that pair. This is the
friendship graph construction of Chv\'atal, Kotzig, Rosenberg and
Davies \cite[Lemma~1]{CKRD}.
No four-cycle can arise. A cycle with one new vertex would exhibit
an old common neighbor for its defining pair, and two new vertices
on a four-cycle would have the same defining pair. The union over
all rounds therefore has exactly one common neighbor for every
distinct pair. Old adjacencies and nonadjacencies are unchanged,
and all common neighbors used in the record persist. The resulting
lattice realizes the failure.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:upper}
There is a computable many-one reduction from \(\Eq(\MOL)\) to
rational solvability of integral polynomials of degree at most four.
\end{proposition}

\begin{proof}
Decide the first two conditions of \eqref{eq:split}. If either fails,
output the constant polynomial \(1\). Otherwise write \(\Phi_{s,t}\)
as \(f_i=0\) and output \(\sum_i f_i^2\). Over \(\Q\) this polynomial
vanishes exactly at the common zeros, and Lemma~\ref{lem:cert} gives
the degree bound.
\end{proof}
\end{samepage}

For finite-dimensional anisotropic Hermitian subspace lattices in
positive characteristic, Ax's theorem decides the common equational
theory once \(\Phi_{s,t}\) is constructed. In characteristic zero
the last condition of \eqref{eq:split} is the whole test. We will
recover \(\HT\) using just three variables in this class.

\section{Testing a Gram matrix by lattice terms}\label{sec:frame}

Fix the matrices in Theorem~\ref{thm:red} and put
\[
       q=\max\{m,r+1\},\qquad n=2q .
\]
In a right vector space over a division ring \(D\), we write \(cx\)
for signed repeated addition of \(x\) when \(c\in\Z\). Equivalently,
\(cx=x(c1_D)\), and \(c1_D\) is central and fixed by any involution.
We will use \(n\) independent axes \(A_0,\ldots,A_{n-1}\). The even
axes will lie in a subspace \(X\) and the odd axes in \(X^\perp\).
For \(x\in A_0\), let \(p_i(x)\) be a copy of \(x\) on axis \(2i-1\)
and \(u_s(x)\) a copy on axis \(2s\), by specified linear isomorphisms.
For each \(i,j\), impose on \(x\in A_0\) the condition
\begin{equation}\label{eq:pairs}
   p_i(x)+\sum_s (B_s)_{ij}u_s(x)
            \ \perp\ y-p_j(y) \qquad(y\in A_0).
\end{equation}
The orthogonality of the two sets of axes eliminates two of the four
terms in the expansion. Taking \(y=x\) leaves exactly
\begin{equation}\label{eq:gram}
    \pair{p_i(x)}{p_j(x)}
      =\sum_s (B_s)_{ij}\pair{u_s(x)}{x}.
\end{equation}
Thus \(A_0\) can supply both the common argument of the maps and one
argument of every scalar pairing on the right. We need a lattice term
whose value consists of the \(x\)'s passing all these tests.

\subsection{Axes and common complements}

For lattice expressions write \(+\) for join and \(\sum\) for a finite
join. A family of axes is independent if each meets the join of its
predecessors in zero. In a modular lattice one may permute such a
family. Indeed, if \(a\wedge p=0\) and \(b\wedge(p+a)=0\), modularity
gives \((p+b)\wedge(p+a)=p\), hence \(a\wedge(p+b)=0\). This proves
invariance under adjacent transpositions.

For now let \(E_0,\ldots,E_{n-1}\) and \(L_1,\ldots,L_{n-1}\) be
arbitrary lattice elements. We want to use the \(E_i\) as axes and
each \(L_i\) as a common complement linking \(E_0\) to \(E_i\).
The following terms restrict the data to where this is possible.
For \(1\leq i<n\) set
\begin{align}
 B'_0&=E_0,\qquad
 B'_i=E_i\wedge\Big(E_i\wedge\sum_{k<i}E_k\Big)^\perp,
       \label{eq:ind}\\
 H_i&=L_i\wedge(B'_0+B'_i),\qquad
 C_i=H_i\wedge\big((H_i\wedge B'_0)+(H_i\wedge B'_i)\big)^\perp,
       \label{eq:clip}\\
 A_0&=B'_0\wedge\bigwedge_{i>0}(C_i+B'_i),\qquad
 D_i=C_i\wedge(A_0+B'_i),\qquad
 A_i=B'_i\wedge(A_0+D_i).
       \label{eq:restrict}
\end{align}
The primes distinguish the intermediate axes from the matrices \(B_s\).

\begin{lemma}\label{lem:frame}
The \(A_i\) are independent, \(A_i\leq E_i\), and \(D_i\) is a common
complement of \(A_0,A_i\) in \([0,A_0+A_i]\). If \(A_0=0\), all
\(A_i,D_i\) vanish. Otherwise the lattice has height at least \(n\).
If the original axes are independent and the \(L_i\) already have the
required complement property, then \(A_i=E_i\) and \(D_i=L_i\).
\end{lemma}

\begin{proof}
The element \(B'_i\) meets \(\sum_{k<i}E_k\) in zero by
\eqref{eq:ind}. Independence passes to the \(A_i\). By
\eqref{eq:clip}, \(C_i\) meets \(B'_0\) and \(B'_i\) in zero.
Modularity and \(A_0\leq C_i+B'_i\) give
\[
 D_i+B'_i=(C_i+B'_i)\wedge(A_0+B'_i)=A_0+B'_i .
\]
Applying the modular law twice to the definition of \(A_i\) gives
\[
 \begin{aligned}
 D_i+A_i&=(D_i+B'_i)\wedge(A_0+D_i)=A_0+D_i,\\
 A_0+A_i&=(A_0+B'_i)\wedge(A_0+D_i)=A_0+D_i .
 \end{aligned}
\]
Both \(D_i\wedge A_0\) and \(D_i\wedge A_i\) vanish since \(D_i\leq C_i\).
Thus if one of \(A_0,A_i\) vanishes, so does the other, as does
\(D_i\). If all axes are nonzero, their successive partial joins give
\(n\) strict steps starting at zero. Finally, for the specified
independent inputs both cuts in \eqref{eq:ind} and \eqref{eq:clip}
remove zero, and \eqref{eq:restrict} retains each input.
\end{proof}

Since \(n\geq4\), every lattice of height at most three gives \(A_0=0\).
The term we construct will lie below \(A_0\). By
Theorem~\ref{prop:proatomic} it therefore suffices in the remaining
calculations to work with subspaces of a finite-dimensional anisotropic
Hermitian space. There is no need to assume that the axes span the
ambient space.

\subsection{Graphs with integer coefficients}

In a subspace lattice, the two projections of \(D_i\) onto \(A_0,A_i\)
in their direct sum are isomorphisms. Choose the sign of
\(\theta_i:A_0\to A_i\) so that
\[
      D_i=\{x-\theta_i(x):x\in A_0\}.
\]
For each integer \(c\) we construct a term \(g_i(c)\) for the graph of
\(-c\theta_i\). Start with \(g_i(0)=A_0\) and \(g_i(1)=D_i\).
Choose \(j>0\) different from \(i\), for example the least such index,
and put
\begin{align*}
 Q_i(c)&=(g_i(c)+A_j)\wedge(D_j+A_i),\\
 M_{ij}^-&=(D_i+D_j)\wedge(A_i+A_j),&
 M_{ij}^+&=(Q_i(1)+A_0)\wedge(A_i+A_j).
\end{align*}
Identify coordinates \(0,i,j\) with copies of \(A_0\). These three
spaces have respective general elements
\[
   (x,-cx,-x),\qquad(0,y,-y),\qquad(0,y,y).
\]
To cancel the last coordinate of the first triple, we must take
\(y=-x\) in the second or \(y=x\) in the third. This gives
\begin{align*}
 g_i(c+1)&=(Q_i(c)+M_{ij}^-)\wedge(A_0+A_i),\\
 g_i(c-1)&=(Q_i(c)+M_{ij}^+)\wedge(A_0+A_i).
\end{align*}
For large coefficients we also use doubling. Construct \(g_i(2)\)
by the first rule at \(c=1\). Then
\begin{equation}\label{eq:double}
 \begin{aligned}
   M_{ij}(2)&=(g_i(2)+D_j)\wedge(A_i+A_j),\\
   g_i(2c)&=(g_j(c)+M_{ij}(2))\wedge(A_0+A_i).
 \end{aligned}
\end{equation}
In fact \(M_{ij}(2)\) consists of \((0,-2y,y)\), which cancels the
third coordinate of \((x,0,-cx)\) at \(y=cx\). These calculations
also apply in characteristic two.

For a definite recursion, construct the graphs for \(0,1,-1,2\) by the initial
values and unit steps. For every other \(c\), write \(c=2b+\epsilon\)
by truncating \(c/2\) toward zero, so \(\epsilon\in\{0,1,-1\}\).
Use the graph for \(b\) on axis \(j\) in \eqref{eq:double}, then take
one unit step if needed. Only one recursive call involves the smaller
coefficient \(b\).
Thus even after expanding the formulas as trees the number of copies
of the axis and complement terms is \(O(\log(2+|c|))\).

\subsection{The orthogonality test}\label{sec:gram}

For \(a\in\Z^{n-1}\) write
\(\theta_a(x)=\sum_{i>0}a_i\theta_i(x)\), and set \(W=\sum_{i>0}A_i\).
The terms
\begin{align}
 \Gamma(a)&=\bigwedge_{i>0}
   \left(g_i(a_i)+\sum_{\substack{k>0\\k\ne i}} A_k\right),
        \label{eq:graphs}\\
 P(a,J)&=A_0\wedge\Big[W+
   \big(\Gamma(a)\wedge(A_0+(W\wedge J^\perp))\big)\Big]
        \label{eq:test}
\end{align}
allow an arbitrary subspace \(J\) as the second input. Each meet factor
in \eqref{eq:graphs} fixes one output coordinate of the graph, so
\(\Gamma(a)=\{x-\theta_a(x):x\in A_0\}\). In the direct sum
\(A_0\oplus W\), the inner meet in \eqref{eq:test} keeps precisely
the graph elements whose \(W\)-component is orthogonal to \(J\).
Adding \(W\) and intersecting with \(A_0\) projects them back to the
input. Thus
\begin{equation}\label{eq:point}
  x\in P(a,J)\quad\Longleftrightarrow\quad
  x\in A_0\ \text{ and }\ \pair{\theta_a(x)}{z}=0
                              \text{ for every }z\in J .
\end{equation}

\begin{samepage}
Restricting \(J^\perp\) to \(W\) before adding \(A_0\) is essential.
In Euclidean four-space with orthonormal basis \(b_0,\ldots,b_3\),
take \(A_i=\mathbb R b_i\) for \(0\leq i\leq3\),
\(D_i=\mathbb R(b_0-b_i)\) for \(1\leq i\leq3\),
and \(X=A_0+A_2\). For \(a=(1,0,0)^\tr\) we have
\(J=D_1=\Gamma(a)\). Since \(b_1\) is not orthogonal to \(b_0-b_1\),
the test gives \(P(a,J)=0\). Omitting the intersection with \(W\)
would give \(A_0+J^\perp=\mathbb R^4\), so the inner meet would
retain the entire graph and the test would return \(A_0\).
\par\end{samepage}

In \(\Z^{n-1}\) let \(e_i\) be the unit column in position \(2i-1\)
and \(h_s\) the unit column in position \(2s\), for \(1\leq i\leq m\)
and \(1\leq s\leq r\). The copies of \(x\) in \eqref{eq:pairs} are
\(p_i(x)=\theta_{e_i}(x)\) and \(u_s(x)=\theta_{h_s}(x)\). Define
\begin{equation}\label{eq:raw}
 T_B^{\rm raw}=
 \bigwedge_{i,j=1}^{m}
 P\left(e_i+\sum_{s=1}^r(B_s)_{ij}h_s,\ D_{2j-1}\right).
\end{equation}
By \eqref{eq:point}, the \(i,j\) test is exactly \eqref{eq:pairs}.

\begin{proposition}\label{prop:yes}
Suppose the \(E_i\) of even index lie below \(X\), and those of odd
index lie below \(X^\perp\). If the quadrics have a common nonzero
rational zero, \(T_B^{\rm raw}=0\) for all such inputs in every
finite-dimensional anisotropic Hermitian subspace lattice.
\end{proposition}

\begin{proof}
Suppose \(0\ne x\in T_B^{\rm raw}\). Since \(A_i\leq E_i\),
the terms \(\pair{p_i(x)}{x}\) and \(\pair{u_s(x)}{p_j(x)}\)
vanish. Taking \(y=x\) in \eqref{eq:pairs} gives \eqref{eq:gram}.
Clear denominators in the rational zero and divide out the common
divisor to obtain a primitive integral zero \(a\). Then
\[
   p=\sum_i p_i(x)a_i,\qquad
   \pair{p}{p}=\sum_s (a^\tr B_s a)\pair{u_s(x)}{x}=0.
\]
Anisotropy gives \(p=0\). The summands lie on independent axes, so
\(p_i(x)a_i=0\) for each \(i\). Applying the inverse isomorphisms
gives \(xa_i=0\) for every \(i\). An integral linear combination of
the \(a_i\) is \(1\), contradicting \(x\ne0\).
\end{proof}

\section{Three variables and rational points}\label{sec:three}

We need terms in \(X,Y,Z\) that place alternate axes under \(X\)
and \(X^\perp\) for every substitution. They need to recover specified
axes and diagonals in only one substitution, the one giving the
counterexample. We first describe this substitution.

\subsection{Two graphs between orthogonal summands}

Let \(D\) be the free skew field over \(\Q\) on the \(r\) self-adjoint
letters \(\xi_1,\ldots,\xi_r\), and let \(\xi\) be the column of these
letters. Give \(D^{2q}\) the ordered basis
\(b_0,\ldots,b_{q-1},f_0,\ldots,f_{q-1}\). In this order take the
Gram matrix
\begin{equation}\label{eq:model}
 \begin{aligned}
 G&=\diag(G_X,G_F),\\
 G_X&=\begin{pmatrix}1&\xi^\tr\\ \xi&I_r\end{pmatrix}
                         \oplus I_{q-r-1},&
 G_F&=\left(\sum_s B_s\xi_s\right)\oplus I_{q-m}.
 \end{aligned}
\end{equation}
An identity block of size zero is omitted.

\begin{proposition}\label{prop:no}
If the quadrics have no common nonzero rational zero, \(G\) is
anisotropic. In its subspace ortholattice put
\(c_{2i}=b_i\) and \(c_{2i+1}=f_i\) for \(0\leq i<q\). The inputs
\[
 E_i=c_iD\quad(0\leq i<n),\qquad
 L_i=(c_0-c_i)D\quad(1\leq i<n)
\]
give \(T_B^{\rm raw}=b_0D\).
\end{proposition}

\begin{proof}
On a rational column the constant term of the form is the sum of
the squares of all coordinates except the first \(m\) coordinates
of the \(f\)-block. If the form vanishes, only these \(m\) coordinates
can remain. Writing them as \(a\), the coefficient of \(\xi_s\) is
now \(a^\tr B_s a\). The hypothesis forces \(a=0\), and
Theorem~\ref{lem:pencil} gives anisotropy over \(D\). Conversely, a
nonzero rational solution placed in the same \(m\) coordinates would
give an isotropic line, contained in its own orthogonal complement.

The input order alternates between the two blocks of \eqref{eq:model}.
Lemma~\ref{lem:frame} fixes these inputs, with
\(\theta_i(b_0\lambda)=c_i\lambda\). In the test for \(i,j\) we have
\[
  \left\langle f_{i-1}+\sum_s (B_s)_{ij}b_s,\,
                    b_0-f_{j-1}\right\rangle
     =-\sum_s (B_s)_{ij}\xi_s+\sum_s(B_s)_{ij}\xi_s=0 .
\]
Right multiplication of the two columns by \(\lambda,\mu\in D\)
multiplies the pairing on the left by \(\lambda^*\) and on the
right by \(\mu\). The vanishing thus holds for every pair of inputs,
as required by \eqref{eq:point}. Each test returns all of \(b_0D\).
\end{proof}

To recover these lines, let the variables have values
\begin{equation}\label{eq:assignment}
 \begin{aligned}
 X&=\spn_D\{b_i:0\leq i<q\},\\
 Y&=\spn_D\{b_i-f_i:0\leq i<q\},\\
 Z&=\spn_D\{b_{i+1}-f_i:0\leq i<q-1\}.
 \end{aligned}
\end{equation}
Then \(F=X^\perp\) is the \(f\)-block. For \(q=4\) the two graphs
link the basis vectors in the order
\[
 b_0\xleftrightarrow{\ Y\ }f_0\xleftrightarrow{\ Z\ }b_1
 \xleftrightarrow{\ Y\ }f_1\xleftrightarrow{\ Z\ }b_2
 \xleftrightarrow{\ Y\ }f_2\xleftrightarrow{\ Z\ }b_3
 \xleftrightarrow{\ Y\ }f_3 .
\]
A link labelled \(Y\) means that the difference of the adjacent
vectors belongs to \(Y\), and likewise for \(Z\). The missing link
at the left end lets us recover the first axis.

In general, following \(Z\) from \(X\) to \(F\) and \(Y\) back to \(X\)
takes \(b_{i+1}\) to \(b_i\). The partial map defined by \(Z\) has
domain \(\spn_D\{b_1,\ldots,b_{q-1}\}\). After \(q-1\) steps the
image is the line \(b_0D\), even though \(b_0\) need not be orthogonal
to the other \(b_i\). Starting there, we can follow the links to the
right to recover the remaining axes and their successive differences.

\subsection{Recovering the axes}

We now use \(X,Y,Z\) as formal variables and \(F=X^\perp\) as an
abbreviation. Put
\begin{equation}\label{eq:shift}
 U_0=X,\qquad U_{k+1}=X\wedge\big(Y+(F\wedge(Z+U_k))\big)
       \quad(0\leq k<q-1),\qquad E_0=U_{q-1}.
\end{equation}
Starting from \(E_0\), go in the other direction. For \(1\leq i<n\)
define
\begin{equation}\label{eq:walk}
 \begin{aligned}
 (V_i,R_i)&=
   \begin{cases}
     (F,Y)&\text{if }i\text{ is odd},\\
     (X,Z)&\text{if }i\text{ is even},
   \end{cases}
 & E_i&=V_i\wedge(R_i+E_{i-1}),\\
 J_i&=R_i\wedge(E_{i-1}+E_i),
 & L_1&=J_1,\qquad
 L_i=(L_{i-1}+J_i)\wedge(E_0+E_i)\quad(i\geq2).
 \end{aligned}
\end{equation}
Define \(T_B\) by using these \(E_i,L_i\) in
\eqref{eq:ind}--\eqref{eq:restrict} and \eqref{eq:raw}, with the
integer graphs constructed in Section~\ref{sec:frame}.

\begin{proof}[Proof of Theorem~\ref{thm:red}]
For any substitution, \eqref{eq:shift} and \eqref{eq:walk} place the
even axes below \(X\) and the odd ones below \(X^\perp\). If a nonzero
rational solution exists, Proposition~\ref{prop:yes} gives the identity
in all the Hermitian spaces of Theorem~\ref{prop:proatomic}. In height
at most three, \(T_B\leq A_0=0\) by Lemma~\ref{lem:frame}. These two
cases prove validity in \(\MOL\).

In the absence of a rational projective point, use \eqref{eq:assignment}
in the space of Proposition~\ref{prop:no}. We claim that
\[
 U_k=\spn_D\{b_0,\ldots,b_{q-1-k}\}\qquad(0\leq k\leq q-1).
\]
Indeed, from this formula at \(k<q-1\), the intersection
\(F\wedge(Z+U_k)\) is spanned by \(f_0,\ldots,f_{q-2-k}\), since
only the corresponding \(b_{i+1}\)-components can be cancelled.
Using \(Y\) gives the formula at \(k+1\). Hence \(E_0=b_0D\).
In \eqref{eq:walk}, \(Y\) takes \(b_jD\) to \(f_jD\), and \(Z\)
takes \(f_jD\) to \(b_{j+1}D\) whenever \(j<q-1\).
Thus \(E_i=c_iD\) and \(J_i=(c_{i-1}-c_i)D\). For \(i\geq2\), the last meet defining
\(L_i\) cancels the \(c_{i-1}\)-coordinate in
\[
       (c_0-c_{i-1})\lambda+(c_{i-1}-c_i)\mu
\]
exactly when \(\lambda=\mu\). Induction gives \(L_i=(c_0-c_i)D\).
Proposition~\ref{prop:no} now yields \(T_B=b_0D\ne0\).

Finally, each \(U_k\) and \(E_i\) has tree size \(O(n)\), and each
\(L_i\) has size \(O(n^2)\), since the preceding term in each recursion
occurs only once. Formula~\eqref{eq:ind} uses the original \(E_k\)
in its sum, so \(B'_i,H_i,C_i\) have size \(O(n^2)\), and
\(A_i,D_i\) have size \(O(n^3)\). For a column \(a\), the graph
\(\Gamma(a)\) uses \(O(n^2)\) axis terms in its sums, and the
integer graphs add \(O(\sum_i\log(2+|a_i|))\) axis and complement
terms by \eqref{eq:double}. Thus, putting
\[
   S_B=\sum_{s,i,j}\log(2+|(B_s)_{ij}|),
\]
the \(m^2\) tests together have expanded size
\(O(m^2 n^5+n^3 S_B)\). This counts binary joins and meets and
requires no sharing of repeated subterms. The explicit recursions
produce the tree in polynomial time.
\end{proof}

\begin{samepage}
For example, take \(m=r=1\) and \(B_1=(1)\). The equation \(a^2=0\)
has no projective point. Already over \(\Q\) one can take
\[
  G_X=\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix},
  \qquad G_F=\diag(1/2,1).
\]
Both blocks are positive definite. The one test pairs \(f_0+b_1\)
with \(b_0-f_0\), giving \(1/2-1/2=0\), and the term returns
\(b_0\Q\). If instead \(B_1=\diag(1,-1)\), then \(a=(1,1)^\tr\)
forces the term to vanish for every substitution. Both systems use
the same four axes.
\end{samepage}

\newpage
\subsection{Excluding points at infinity}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:equiv}]
We reduce an arbitrary instance of \(\HT\) to the right side of
\eqref{eq:red}. Express a polynomial evaluation by an arithmetic
circuit and introduce a variable for the output of each gate.
The gate equations and the requirement that the final output vanish
give equations of degree at most two in variables \(z_i\), including
the original inputs. Homogenize each equation to degree two with a
common variable \(u\). Simply homogenizing could introduce nonzero
solutions at \(u=0\). Adjoin two equations
\begin{equation}\label{eq:pell}
 t^2-2w^2=u^2,\qquad
 \sum_i z_i^2+\sum_{j=1}^4 y_j^2=t^2 .
\end{equation}
If \(u=0\), the irrationality of \(\sqrt{2}\) forces \(t=w=0\).
The sum of squares then forces every other coordinate to vanish.

For an affine solution take \(u=1\). Write
\(t+w\sqrt2=(3+2\sqrt2)^N\). Taking norms gives the first equation,
and \(t\) tends to infinity with \(N\). Choose \(N\) so that
\(t^2>\sum_i z_i^2\). Every nonnegative rational \(a/b\), with
\(a,b\) integers and \(b>0\), is a sum of four rational squares.
Indeed, apply Lagrange's four-square theorem to \(ab\) and divide the
four integers by \(b\). This supplies the \(y_j\). Conversely, any
nonzero homogeneous solution has \(u\ne0\), so division by \(u\)
recovers an affine solution.

Doubling the quadratic equations if necessary gives symmetric
integral matrices. Theorem~\ref{thm:red} now gives the reduction
to three variables. The inclusions of the alphabets give reductions
from three to \(k\) variables and then to unrestricted identities.
Proposition~\ref{prop:upper} closes the chain.
\end{proof}

By Proposition~\ref{prop:pair} and Lemma~\ref{lem:cert}, solvability
of \(\Phi_{s,t}\) over \(\Q\) alone tests validity in all
finite-dimensional anisotropic Hermitian subspace lattices of
characteristic zero. The counterexamples in Theorem~\ref{thm:red}
belong to this class, so its three-variable equational theory is
many-one equivalent to \(\HT\). Subspace lattices over division rings
also satisfy the Arguesian law. Hence the same reduction from \(\HT\)
works for proatomic Arguesian MOLs, giving, with \cite{BB}, a negative
answer to \cite[Problem~5.6]{HR}.

For finite-dimensional complex Hilbert lattices the common equational
theory is decidable \cite[Theorem~4.6]{HW}. How much of the geometry
in our construction can we fix? Take the polynomial
\(P(N,\mathbf W)\) from Corollary~\ref{cor:main} and a fixed circuit
with a constant gate for the input \(a\in\mathbb N\). Only the coefficient
in the equation for this gate need vary. For the resulting matrices
\(B(a)\), the numbers \(m,r\), the height \(2q\), the skew field \(D\)
and its involution are fixed. Write \(\mathcal C\) for the class
of subspace ortholattices obtained by letting the anisotropic Hermitian
form on \(D^{2q}\) vary. With \(G(a)\) as in \eqref{eq:model}, we have
\[
  \begin{aligned}
     a\in E &\quad\Longleftrightarrow\quad
                    \mathcal C\models T_{B(a)}=0,\\
     a\notin E &\quad\Longleftrightarrow\quad
                    G(a)\text{ is anisotropic over }D .
  \end{aligned}
\]
Indeed, a rational projective point forces the identity in every member of
\(\mathcal C\) and gives an isotropic line for \(G(a)\). In its
absence, \(G(a)\) itself supplies the member of \(\mathcal C\) in
which the identity fails. For a specified \(G(a)\), deciding whether
orthogonal complementation makes the subspace lattice an MOL would
therefore decide the complement of \(E\). The dimension,
the scalars and the involution remain fixed throughout.

\clearpage
\printbibliography
\end{document}